\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\PP}{\mathbb P}\newcommand{\EE}{\mathbb E}
\newcommand{\Cs}{C_{*}}
\title{The critical probability for the 3-star\\ in bootstrap percolation on the hypercube}
\author{Zackary Loevseth\\[2pt]\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
Every edge of the $n$-dimensional hypercube is active at the start independently with probability $p$. If a vertex has two active edges, all its edges become active. This is graph bootstrap percolation for the star $K_{1,3}$, and $p_c(n)$ is the probability $p$ at which all edges become active with probability $1/2$. Zakharov, Zhu and Zhukovskii proved that $\log p_c(n)=-\Theta(\sqrt n)$ and asked for the asymptotic behaviour. We show that
\[ p_c(n)=\bigl(2^{5/2}\lambda+o(1)\bigr)\,n^{-2}\,2^{-\sqrt{2n}},\qquad 2^{5/2}\lambda=8.4178\ldots, \]
where $\lambda=1.48807\ldots$ is the smallest positive zero of $\sum_{j\ge0}(-z)^j/(j!\,2^{j(j-1)/2})$, a constant known from the count of acyclic digraphs. The transition is sharp. At the constant itself the probability that all edges become active is $O(n^{-2})$.
\end{abstract}

\section{Result}
Let $Q_n$ be the graph on $\{0,1\}^n$ in which two vertices are adjacent if they differ in one coordinate. Every edge is \emph{active} at the start with probability $p$, independently. Whenever a vertex has at least two active edges, all its edges become active. Let $P_n(p)$ be the probability that in the end all edges are active, and $p_c(n)=\inf\{p:P_n(p)\ge1/2\}$. In the language of graph bootstrap percolation this is the $K_{1,3}$-process on $Q_n$. We write $\log$ for the logarithm to base $2$ and $\ln$ for the natural one. Let
\[ F(z)=\sum_{j\ge0}\frac{(-z)^j}{j!\,2^{\binom j2}},\qquad h_n=n^{-2}2^{-\sqrt{2n}},\qquad \Cs=2^{5/2}\lambda, \]
where $\lambda=1.488078\ldots$ is the smallest positive zero of $F$, so that $\Cs=8.417843\ldots$.
\begin{theorem}\label{main}
\begin{enumerate}
\item[(a)] For fixed $C>0$, $P_n(Ch_n)\to0$ if $C\le\Cs$, and $P_n(Ch_n)\to1$ if $C>\Cs$. So $p_c(n)=(\Cs+o(1))\,h_n$.
\item[(b)] $P_n(\Cs h_n)=O(n^{-2})$ and
\[ p_c(n)\ge \Cs\Bigl(1+(\sqrt2+o(1))\frac{\ln n}{\sqrt n}\Bigr)h_n . \]
\item[(c)] If $C>\Cs$ and $0<\alpha<\sqrt2\,\log(C/\Cs)$, then $1-P_n(Ch_n)\le 2^{-2^{\alpha\sqrt n}}$ for all large $n$.
\end{enumerate}
\end{theorem}

Zakharov, Zhu and Zhukovskii \cite{ZZZ} determined $p_c(Q_n,F)$ for all graphs $F$ of minimum degree at least two and asked for its asymptotic behaviour when the minimum degree is one \cite[Question 6.1]{ZZZ}. For $K_{1,3}$ they proved $-5\sqrt n\le\log p_c(n)\le-\frac15\sqrt n$ and left the leading constant open. Theorem \ref{main} answers their question for this graph, and gives $-\log p_c(n)/\sqrt n\to\sqrt2$. For other stars and for general $F$ with minimum degree one it says nothing.

The related process on vertices, in which a vertex becomes active when two neighbors are, was settled by Balogh, Bollob\'as and Morris \cite{BBM}. Its critical probability is $(16\lambda'+o(1))\,n^{-2}2^{-2\sqrt n}$, where $\lambda'\approx1.166$ is the smallest positive zero of $\sum(-z)^j/(j!\,2^{j(j-1)})$, and Chen and Yang \cite{CY} found the next term. A coupling \cite[Lemma 6.2]{ZZZ} transfers this to edges with a loss that leaves every limit of $-\log p_c(n)/\sqrt n$ between $1$ and $2$ possible.

\paragraph{How slowly it converges.} For small $n$ the ratio $p_c(n)/h_n$ is far from $\Cs$. A numerical calculation in which a single subcube grows step by step gives the values in Table \ref{tab}, which are not rigorous. For $n\le20$ simulations of the whole process gave medians between $17$ and $21$. The excess over $\Cs$ fits a factor $\exp(c\ln n/\sqrt n)$ with $c=1.37$, $1.38$ and $1.38$ in the last three columns, which suggests that the lower bound in (b) has the right second term. I have no proof of a matching upper bound.
\begin{table}[h]\centering
\begin{tabular}{c|cccccc}
$n$&$20$&$10^2$&$10^3$&$10^4$&$10^5$&$10^6$\\\hline
$p_c(n)/h_n$&$18.5$&$15.3$&$11.3$&$9.55$&$8.85$&$8.58$
\end{tabular}
\caption{Numerical values of $p_c(n)/h_n$. The limit is $8.4178\ldots$.}\label{tab}
\end{table}

\paragraph{The idea.} All edges at a vertex become active at a cost of two edges. After that a subcube grows by one coordinate for each further edge near it. A subcube of dimension $k$ needs about $k+2$ edges, and once $k$ exceeds $\sqrt{2n}$ growth is almost certain. So $p_c(n)$ is determined by the number of ways to place about $\sqrt{2n}$ edges. If the order of the steps is counted as well, some sets of edges are counted many times. The dependencies between $m$ consecutive steps form an acyclic digraph on the $m$ new coordinates, and the digraph with some further data determines the edges. This is where the number of acyclic digraphs and the constant $\lambda$ come from. For the upper bound on $p_c(n)$ a second moment argument is applied to a search that reveals few edges.

\section{Subcubes and certificates}
Let $I$ be the set of edges that are active at the start. A vertex \emph{fires} if it has two edges, each of which lies in $I$ or leads to a vertex that has fired. At each time the active edges are those in $I$ and those at fired vertices, so firing one vertex after the other describes the process. By monotonicity the final set of fired vertices does not depend on the order. For $n\ge2$ all edges are active in the end if and only if all vertices fire, because a vertex all of whose edges are active can fire.

A \emph{face} is a subcube, given by fixing some coordinates. The others are \emph{free}, and their number is the dimension. The \emph{span} of two faces is the smallest face that contains both. A face has \emph{fired} if all its vertices have.
\begin{lemma}\label{faces}
\begin{enumerate}
\item[(i)] Let a face $A$ have fired, and let $A'$ be the parallel face obtained by changing one fixed coordinate. If one vertex of $A'$ fires, all of $A'$ fires.
\item[(ii)] If two faces of dimensions $i$ and $j$ have fired and their distance is at most two, their span fires. Its dimension is at most $i+j+2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Every vertex of $A'$ has a neighbor in $A$. So a vertex of $A'$ fires as soon as a neighbor in $A'$ has fired, and $A'$ is connected.

(ii) Let $u\in A$ and $v\in B$ be vertices of the two faces at the smallest distance. They differ exactly in the coordinates that are fixed in both faces with different values. If there are two of these, the vertex $w$ that agrees with $u$ in one and with $v$ in the other has the fired neighbors $u$ and $v$ and fires. By (i), used at $w$ if needed and then at $v$, these coordinates can be freed one after the other. This gives a fired face that contains $A$ and $v$. If a coordinate is free in $B$ and still fixed in the present face, the neighbor of $v$ in this direction lies in $B$ and has fired, so by (i) the coordinate can be freed. In the end the free coordinates are those of $A$, those of $B$ and at most two more.
\end{proof}

A \emph{certificate} is a pair $(A,S)$ of a face and a set of edges, its \emph{support}, obtained by the following rules.
\begin{enumerate}
\item[(R1)] A single vertex with two of its edges.
\item[(R2)] From $(A,S)$ with a vertex $v$ at distance one from $A$ and an edge $e$ at $v$ other than the one to $A$: the face obtained from $A$ by freeing the coordinate in which $v$ differs from $A$, with the support $S\cup\{e\}$. We call this a \emph{unary step}.
\item[(R3)] From $(A,S)$ and $(B,T)$ with $S\cap T=\emptyset$, where $A$ and $B$ have distance at most two and neither contains the other: the span of $A$ and $B$ with the support $S\cup T$. We call this a \emph{merge}.
\end{enumerate}
Each edge of the support has an end in the face. In (R2) both ends of $e$ lie outside $A$, so $e$ is new. In (R3) the dimension of the span is larger than those of $A$ and $B$. If $S\subseteq I$, Lemma \ref{faces} shows that $A$ fires.
\begin{lemma}\label{cert}
Let $n\ge2$. If all edges become active, there is a certificate $(Q_n,S)$ with $S\subseteq I$.
\end{lemma}
\begin{proof}
Keep a list of certificates with pairwise disjoint supports in $I$, at first empty. As long as two faces in the list have distance at most two, remove one of them if it lies in the other, and otherwise merge them. When this ends, let $U$ be the union of the faces. If $U\ne Q_n$, there is a vertex $v\notin U$ that can fire when $U$ has fired. It has at most one neighbor in $U$, because a vertex outside a face has at most one neighbor in it, and neighbors in two faces would put these at distance at most two. If $v$ has no neighbor in $U$, use (R1) with two edges of $I$ at $v$. If it has one, in the face $A$, use (R2) with an edge of $I$ at $v$ that does not lead to $U$, and put the new certificate in the place of the one for $A$. The new edges have both ends outside $U$. All supports in the list consist of edges with an end in $U$, so the new edges are in none of them. Now merge again. Additions enlarge $U$, merges and removals do not make it smaller and shorten the list, so the procedure ends with $U=Q_n$. If there were still two faces, some two of them would have distance at most one, as $Q_n$ is connected. So one face is left.
\end{proof}

\section{Acyclic digraphs}
Let $D_m$ be the number of acyclic digraphs on $m$ labelled vertices, without loops and multiple arcs, and
\[ b_m=\frac{D_m}{m!\,2^{\binom m2}},\qquad a_m=\frac1{m!\,2^{\binom m2}}\sum_G2^{-s(G)}, \]
where the sum is over these digraphs and $s(G)$ is the number of sources, the vertices without incoming arcs. Let $a_0=b_0=1$.
\begin{lemma}\label{dag}
Let $\beta=1/\lambda$. Then $\beta\ge\frac12$, $\beta^m\le b_m\le3\beta^m$ for all $m\ge0$, and $a_m^{1/m}\to\beta$.
\end{lemma}
\begin{proof}
Every acyclic digraph has an ordering of its vertices in which all arcs go forward. This gives $b_m\le1$. The digraphs that contain all arcs between consecutive vertices of an ordering have only this one, so $b_m\ge2^{-(m-1)}$ for $m\ge1$. If the first $u$ vertices of an ordering are split from the last $v$, we get $D_{u+v}\le\binom{u+v}uD_uD_v2^{uv}$, that is, $b_{u+v}\le b_ub_v$. So $b_m^{1/m}$ converges to $\beta_0=\inf_{m\ge1}b_m^{1/m}\ge\frac12$, and $b_m\ge\beta_0^m$. Inclusion and exclusion over sets of sources gives the known recursion \cite{RRW}
\[ D_m=\sum_{j=1}^m(-1)^{j+1}\binom mj2^{j(m-j)}D_{m-j}\qquad(m\ge1), \]
which says that $F(z)\sum_mb_mz^m=1$ for $|z|<1/\beta_0$. As $z$ increases to $1/\beta_0$ the series tends to infinity, because $b_m\ge\beta_0^m$. So $F(1/\beta_0)=0$, and $F$ has no smaller positive zero. Hence $\beta_0=1/\lambda=\beta$.

For the upper bound let $f_j=(-1)^j/(j!\,2^{\binom j2})$. For $0<z\le\frac32$ and $j\ge1$ the quotient of the absolute values of the terms $j+1$ and $j$ of $F(z)$ is $z/((j+1)2^j)\le\frac38$. So for $0<z\le1$ we have $F(z)>1-z\ge0$, and $F(\frac32)<\sum_{j=0}^4f_j(\frac32)^j=-\frac{37}{8192}$. Therefore $1<\lambda<\frac32$. Write $F(z)=(1-\beta z)G(z)$ with $G(z)=1+\sum_{k\ge1}g_kz^k$. Then
\[ g_k=\sum_{j=0}^kf_j\beta^{k-j}=-\sum_{s\ge1}f_{k+s}\lambda^s, \]
since $F(\lambda)=0$. The last series alternates and its terms decrease, so $|g_k|\le|f_{k+1}|\lambda$ and
\[ \sum_{k\ge1}|g_k|\lambda^k\le\sum_{j\ge2}\frac{(3/2)^j}{j!\,2^{\binom j2}}<\frac23 . \]
So $1/G(z)=\sum_sc_sz^s$ with $\sum_s|c_s|\lambda^s\le(1-\frac23)^{-1}=3$. From $\sum b_mz^m=1/F(z)$ we get $b_m=\sum_{s=0}^m\beta^{m-s}c_s\le3\beta^m$.

Clearly $a_m\le b_m$. Let $H=\lceil m^{2/3}\rceil$. A digraph with at least $H$ sources has an ordering that begins with $H$ sources, and there are no arcs between these. So there are at most $\binom mH(m-H)!\,2^{\binom m2-\binom H2}$ such digraphs, which is at most the fraction $2^{m-1-\binom H2}/H!=o(1)$ of all. The others have weight at least $2^{-H}$ in $a_m$. So $a_m\ge(1-o(1))2^{-H}b_m$ and $a_m^{1/m}\to\beta$.
\end{proof}

\begin{lemma}\label{count}
From a given face of dimension $i$, a sequence of $m$ unary steps leads to at most
\[ \binom{n-i}mD_m(2^in)^m\le b_m\,n^{2m}\,2^{im+\binom m2} \]
different pairs of a face and a set of new edges.
\end{lemma}
\begin{proof}
Let $L$ be the set of the $m$ freed coordinates. When $d\in L$ is freed, a vertex $v_d$ at distance one from the present face is used. Compared with the original face it differs in $d$ and in a set of coordinates of $L$ that were freed before. Draw an arc from each of these to $d$. This gives an acyclic digraph on $L$. In the coordinates of $L$ that were freed later, $v_d$ agrees with the original face. So the set $L$, the digraph, the values of $v_d$ in the $i$ coordinates that were free at the beginning, and the direction of the new edge at $v_d$, for all $d$, determine the final face and all new edges, whatever the order of the steps was.
\end{proof}

\section{The lower bound}\label{low}
\begin{proposition}\label{lower}
There is a constant $A'$ such that for all $n$ and $C>0$ with $9\le\sqrt{2n}-\log C<n$, and $\delta=\log(C/\Cs)$,
\[ \log P_n(Ch_n)\le\sqrt{2n}\,\delta-\frac{\delta^2}2-2\log n+A' . \]
\end{proposition}
With $C=\Cs$ this gives $P_n(\Cs h_n)=O(n^{-2})$, and by monotonicity $P_n(Ch_n)\to0$ for all $C\le\Cs$. Let $p_c(n)=C_nh_n$. As $P_n$ is continuous, $P_n(C_nh_n)=\frac12$, and so $C_n>\Cs$ for large $n$. If $C_n>2\Cs$, the bound in (b) holds for large $n$. If $C_n\le2\Cs$, the proposition gives $-1\le\sqrt{2n}\,\delta-2\log n+A'$, hence $\delta\ge(2\log n-A'-1)/\sqrt{2n}$ and
\[ \frac{C_n}{\Cs}=2^\delta\ge1+\delta\ln2\ge1+\frac{2\ln n-O(1)}{\sqrt{2n}} . \]
So Proposition \ref{lower} implies part (b) of the theorem and the first half of (a).

\begin{proof}[Proof of Proposition \ref{lower}]
Let $p=Ch_n$, $t=\sqrt{2n}-\log C$, $x=n^2p=2^{-t}$ and $M=\lfloor t\rfloor$. So $9\le M<n$, and $p<1$.

\emph{Weights.} For $0\le k<M$ let $Z_k$ be $n^22^{-n}$ times the sum of $p^{|S|}$ over all certificates $(A,S)$ with $\dim A=k$. Each pair $(A,S)$ is counted once. Let $Z_M$ be $n^22^{-n}$ times the same sum over the pairs with $\dim A\ge M$ that arise by a single step (R2) or (R3) from certificates of dimensions less than $M$. If there is a certificate $(Q_n,S)$ with $S\subseteq I$, then going back in its construction, always to a face of dimension at least $M$ if there is one, we find such a pair with support in $I$. By Lemma \ref{cert} and the union bound,
\begin{equation}\label{union}
P_n(p)\le2^nn^{-2}Z_M .
\end{equation}
By (R1), $Z_0=n^2\binom n2p^2\le x^2/2$.

If the last step is a merge of faces of dimensions $i\ge j$ that is counted in $Z_k$, then
\begin{equation}\label{ij}
0\le j\le i<k\le i+j+2 .
\end{equation}
For given $i,j$ these merges contribute at most $2^{i+j}Z_iZ_j$ to $Z_k$. Indeed, the first face has $2^i$ vertices, and each has $1+n+\binom n2\le n^2$ vertices at distance at most two. By symmetry the weights $p^{|S|}$ of the certificates of dimension $j$ whose face contains a given vertex sum to $2^jZ_j/n^2$. The supports are disjoint, so the weights multiply, and for an upper bound we may sum over all pairs.

Let $B_k=x^{k+2}2^{\binom k2}$ and $u_k=Z_k/B_k$, and
\[ V_k=\sum_{i,j}R_{kij}\,u_iu_j,\qquad R_{kij}=2^{i+j}\frac{B_iB_j}{B_k}, \]
where the sum is over the pairs in \eqref{ij}. Choose a construction for each pair $(A,S)$ counted in $Z_k$ and go back from its end to the last step that is not unary. This is a use of (R1) or a merge counted in $Z_K$ for some $K\le k$. For $k=M$ we choose a construction whose last step starts from dimensions less than $M$. If this step is unary, then $\dim A=M$, and if it is a merge, then $K=M$ and no unary steps follow, even if $\dim A>M$. By Lemma \ref{count}, the $k-K$ unary steps after it contribute a factor of at most $b_{k-K}x^{k-K}2^{K(k-K)+\binom{k-K}2}=b_{k-K}B_k/B_K$. So for $1\le k\le M$
\begin{equation}\label{rec}
u_k\le b_ku_0+\sum_{K=1}^kb_{k-K}V_K,\qquad u_k\le u_{k-1}+V_k .
\end{equation}
The second inequality considers only the last step.

\emph{The size of $R_{kij}$.} Let $g=k-i\ge1$ and $d=i+j+2-k\ge0$, so $j=g-2+d$. A direct calculation gives
\begin{equation}\label{R}
\log R_{kij}=-(g-1)(i+1)+d\Bigl(\frac{j+g-1}2-t\Bigr)\le-(g-1)(i+1)-\frac{dt}2,
\end{equation}
since $j+g\le i+g=k\le t$.

\emph{A first bound: $u_k\le2^k$ for $0\le k\le M$.} This holds for $k=0$. By induction, $u_k/2^k\le\frac12+\sum R_{kij}2^{i+j-k}$, and $2^{i+j-k}=2^{d-2}$. If $d=0$, then $g\ge2$ and $(g-1)(i+1)=k-1+(g-2)i\ge k-1$. There are at most $k$ such pairs, and together they contribute at most $k2^{-(k-1)}/4\le\frac14$. For each $d\ge1$ there are at most $k\le t$ pairs, and with $y=2^{1-t/2}$ they contribute together at most $\frac t4\sum_{d\ge1}y^d=\frac{ty}{4(1-y)}$. This is decreasing for $t\ge9$ and less than $\frac14$ at $t=9$.

\emph{The main bound: $u_k\le A\beta^k$ for $0\le k\le M$ with an absolute constant $A$.} By \eqref{rec}, Lemma \ref{dag} and $u_0\le\frac12$,
\begin{equation}\label{main-rec}
\frac{u_k}{\beta^k}\le\frac32+3\sum_{K=1}^k\frac{V_K}{\beta^K}\qquad(1\le k\le M).
\end{equation}
The constants $K_0$ and $A$ are chosen below and do not depend on $k$, $n$ or $C$. Suppose the bound holds below $k$. For a pair $i\ge j$ in $V_K$, $K\le k$, we use $u_i\le A\beta^i$ and $u_j\le2^j$. Now $g=K-i$ and $d=i+j+2-K$. By $\beta\ge\frac12$, \eqref{R} and $i+1\ge(i+j+2)/2\ge K/2$,
\[ \frac{R_{Kij}u_iu_j}{A\beta^K}\le2^{g+j}R_{Kij}\le2^{E},\qquad E=2g-2+d-(g-1)\frac K2-\frac{dt}2=(g-1)\Bigl(2-\frac K2\Bigr)+d\Bigl(1-\frac t2\Bigr). \]
Let $K\ge4$. If $d=0$, then $g\ge2$ and $E\le2-K/2$. If $d\ge1$, then $E\le1-t/2\le2-K/2$. There are at most $K^2$ pairs, so $V_K\le A\beta^KK^22^{2-K/2}$. Choose $K_0\ge4$ with $3\sum_{K\ge K_0}K^22^{2-K/2}\le\frac14$. For $K<K_0$ the first bound and $R_{Kij}\le1$ give $V_K\le K^22^{2K}$. Let
\[ A=\max\Bigl\{(2/\beta)^{K_0},\;3+6\sum_{1\le K<K_0}\beta^{-K}K^22^{2K}\Bigr\}. \]
For $k<K_0$ the claim follows from the first bound. For $k\ge K_0$ the right side of \eqref{main-rec} is at most $\frac A2+\frac A4<A$.

\emph{Conclusion.} By \eqref{union}, $\log P_n(p)\le n-2\log n+\log A-M\log\lambda-t(M+2)+\binom M2$. With $M=t-\theta$, $0\le\theta<1$, we have $-M\log\lambda\le-t\log\lambda+\log\lambda$ and $-t(M+2)+\binom M2=-\frac{t^2}2-\frac{5t}2+\frac{\theta(\theta+1)}2$. Put $\ell=\log\Cs=\frac52+\log\lambda$, so that $t=\sqrt{2n}-\ell-\delta$. Then
\[ -\frac{t^2}2-t\ell=-\frac{(t+\ell)^2}2+\frac{\ell^2}2=-n+\sqrt{2n}\,\delta-\frac{\delta^2}2+\frac{\ell^2}2, \]
and the claim follows with $A'=\log A+\log\lambda+1+\ell^2/2$.
\end{proof}

\section{The upper bound}\label{up}
Let $C>\Cs$, and fix $C'$ with $\Cs<C'<C$. In this section every edge is \emph{open} with probability $q=C'h_n$, independently. Let $r=\sqrt{2n}$, $t=r-\log C'$ and $x=n^2q=2^{-t}$. By Lemma \ref{dag}, $\frac1m\log a_m\to-\log\lambda=\frac52-\log\Cs$. So there is a fixed $m\ge1$ with
\begin{equation}\label{m}
\eta=\log C'-\frac52+\frac{\log a_m}m>0 .
\end{equation}
Let $k_0=m\lfloor(r-(m+5)\log n)/m\rfloor$ and $k_1=\lceil r+4\log n\rceil$. We take $n$ large enough for $0<k_0<k_1<n-m$ and $Ch_n\le1$. Constants in $O(\cdot)$ may depend on $C'$ and $m$.

\subsection*{The search}
For each vertex $v$, the \emph{anchor}, we define a search that tests edges one by one. First it tests the edges at $v$ in directions $1$ and $2$. If they are not both open, it fails. Otherwise it starts with the face $\{v\}$ and frees one coordinate after the other. Let $A$ be the present face, $i$ its dimension. For a vertex $u\in A$ and two different fixed coordinates $d,e$ consider the edge from $u+d$ to $u+d+e$, where $u+d$ is $u$ with coordinate $d$ changed. The end $u+d$ has distance one from $A$ and the other end distance two, so the edge determines $u,d,e$. If the edge is open and $A$ can fire, then $u+d$ can fire, and by Lemma \ref{faces}(i) the coordinate $d$ can be freed. We call this edge a \emph{candidate} for $d$.

While $i<k_0$, the search tests all candidates in a fixed order until one is open. While $k_0\le i<k_1$, it only tests the candidates for which $u$ differs from $v$ in the coordinate that was freed last. In both cases it frees the coordinate $d$ of the first open candidate, and it fails if there is none. It succeeds when the dimension is $k_1$. An edge that was tested before is not tested again, its state is remembered. The order depends only on $d$, $e$ and the set of coordinates in which $u$ and $v$ differ. So the searches for different anchors are translates of each other, where a \emph{translation} of $Q_n$ changes a fixed set of coordinates in all vertices. If the search succeeds, the final face fires when all open edges are active at the start.

\subsection*{The probability of success}
\begin{lemma}\label{group}
Let $i<k_0$ be a multiple of $m$. Given any course of the search up to a face of dimension $i$, the conditional probability that the next $m$ steps succeed is at least $(1-o(1))\,a_m\,x^m\,2^{im+\binom m2}$, uniformly in $i$ and in the course.
\end{lemma}
\begin{proof}
Let $A$ be the face reached and, for $i>0$, let $f$ be the coordinate freed last. Given the course, the edges not yet tested are open independently with probability $q$. An edge tested earlier in a step had an end at distance one from an earlier face, and all earlier faces lie in the part of $A$ where the coordinate $f$ is as in $v$. Every edge that was found open has an end in $A$, and so have the first two edges.

As $k_0$ is a multiple of $m$, the next $m$ steps all begin at dimensions less than $k_0$, so all candidates may be tested in them.

We define sets of $m$ edges, called \emph{patterns}. Choose a set $L$ of $m$ coordinates fixed in $A$ and an acyclic digraph $G$ on $L$. For $d\in L$ let $S_d$ consist of $d$ and all $c$ with an arc from $c$ to $d$. For each $d\in L$ choose a vertex $u_d\in A$ and a coordinate $e_d$ that is fixed in $A$ and not in $L$. If $d$ is a source of $G$ and $i>0$, we require that $u_d$ differs from $v$ in the coordinate $f$. The pattern consists of the edges from $w_d=u_d+S_d$ to $w_d+e_d$ for $d\in L$, where $u+S$ is $u$ with the coordinates in $S$ changed.

\emph{No edge of a pattern was tested before.} For $i=0$ this is clear, because $w_d\ne v$ and $w_d+e_d\neq v$. Let $i>0$. An edge tested in an earlier step has an end at distance one from an earlier face. Both ends of the edge for $d$ have distance at least two from every earlier face. If $d$ is not a source this holds because $|S_d|\ge2$. If $d$ is a source it holds because of the coordinates $d$ and $f$. The first two edges have an end in $A$, the edges of a pattern do not.

\emph{A pattern determines $L$, $G$ and all $u_d,e_d$.} The end $w_d$ of its edge is the one nearer to $A$, so the pattern determines the sets $S_d$ as a family, and $L$ is their union. The sets are different for different $d$, because $S_d=S_{d'}$ would give arcs from $d$ to $d'$ and from $d'$ to $d$. We have to see which set belongs to which $d$. In an ordering of $L$ in which all arcs of $G$ go forward, each $S_d$ contains $d$ and otherwise only earlier coordinates. If $\pi$ is a bijection from the sets to $L$ with $\pi(S)\in S$ for all $S$, then going through the ordering we get $\pi(S_d)=d$ for each $d$, since the earlier elements of $S_d$ are already used. So there is only one such bijection.

\emph{Probability.} Let $\mathcal U$ be the set of edges from distance $h$ to distance $h+1$ from $A$, for $1\le h\le m$. Then $|\mathcal U|\le m2^in^{m+1}$, and $\mathcal U$ contains no edge that was found open. It contains all edges of the patterns and all candidates that can occur in the next $m$ steps. For a pattern let $E$ be the event that its edges are the only open ones in $\mathcal U$. These events are disjoint. Edges of $\mathcal U$ that were tested before are closed, which only helps, and the edges of the pattern were not tested. So each event has conditional probability at least $q^m(1-q)^{|\mathcal U|}=(1-o(1))q^m$, because $q|\mathcal U|\le C'mn^{m-1}2^{k_0-r}\le C'mn^{-6}$.

\emph{On $E$ the next $m$ steps succeed.} Suppose that the coordinates in $J\subsetneq L$ have been freed and that $J$ contains with each $d$ all $c$ that have an arc to $d$. For $d\in L\setminus J$ the edge from $w_d$ to $w_d+e_d$ is a candidate if and only if $S_d\setminus J=\{d\}$, and then it is a candidate for $d$. For $d\in J$ the edge has an end in the present face and is no candidate. As $G$ is acyclic, there is a $d\in L\setminus J$ with $S_d\setminus J=\{d\}$. So there is an open candidate, and each open candidate leads to a set $J\cup\{d\}$ with the same property.

\emph{Counting.} The number of patterns is at least
\[ \binom{n-i}m(n-i-m)^m2^{im}\sum_G2^{-s(G)}=(1-o(1))\,n^{2m}2^{im+\binom m2}a_m, \]
since $i=O(\sqrt n)$. Multiplying by $(1-o(1))q^m$ and using $x=n^2q$ gives the claim.
\end{proof}

For $k_0\le i<k_1$ there are $N_i=2^{i-1}(n-i)(n-i-1)$ candidates that may be tested. None was tested before, by the argument for sources in the last proof. So the step succeeds with conditional probability $1-(1-q)^{N_i}\ge(1-e^{-1})\min(1,qN_i)$, which is at least a constant times $\min(1,x2^i)\ge n^{-O(1)}$. There are $O(\log n)$ such steps.

Let $X$ be the number of anchors whose search succeeds. The first two edges are open with probability $q^2=x^2n^{-4}$. The numbers $im+\binom m2$ for $i=0,m,\dots,k_0-m$ add up to $\binom{k_0}2$. So
\begin{equation}\label{EX}
\log\EE X\ge n-4\log n-(k_0+2)t+\binom{k_0}2+\frac{k_0}m\log a_m-o(r)=\eta r+o(r).
\end{equation}
For the equality write $k_0=r-s$ with $s=O(\log n)$. Then $-k_0t+\frac{k_0^2}2=-\frac{r^2}2+r\log C'+O(\log^2n)$, and $\frac{r^2}2=n$. The term $-\frac52r$ in $\eta r$ comes from $-2t$ and from $-\frac{k_0}2$ in $\binom{k_0}2$.

\subsection*{The variance}
Let $R=2+n^22^{k_1}$. No search tests more than $R$ edges. The expected number $\Lambda$ of tests in one search is at most $2+q^2R=2+o(1)$, since more than two edges are tested only if the first two are open.

Suppose the search from $v$ succeeds, and let $T$ be its course, that is, the edges tested and their states. The conditional distribution given $T$ is obtained from the original one by replacing the states of the tested edges by those in $T$. For another anchor $y$, or $y=v$, this can change the result only if the search from $y$, in the original configuration, tests an edge whose state is changed, because up to the first such edge the two searches from $y$ are the same. For every edge $e$,
\[ \sum_y\PP(\text{the search from $y$ tests }e)\le2\Lambda, \]
because the distribution of the open edges is invariant under translations, the searches are translates, and exactly two translations take a given edge to a given edge of the same direction. At most $k_1+2$ edges are open in $T$. If $e$ is closed in $T$, a change needs $e$ to be open in the original configuration. This has probability $q$ and is independent of the event that $e$ is tested, because this event is decided before $e$ is tested. So
\[ \EE[X\mid T]\le\EE X+2\Lambda(k_1+2+qR)=\EE X+O(n^4), \]
since $qR=O(1)+C'2^{k_1-r}=O(n^4)$. Taking the average over all successful courses and summing over $v$ we get $\EE X^2\le(\EE X)^2+O(n^4)\,\EE X$. By Chebyshev's inequality and \eqref{EX}, $\PP(X=0)\le O(n^4)/\EE X\to0$.

\subsection*{The end of the proof of (a)}
Let the edges open with probability $q=C'h_n$ be active at the start, and in addition every edge independently with probability $q'=(C-C')h_n$. With probability tending to one there is a successful anchor. Take the first one in a fixed order. Its face fires. Free the remaining coordinates in a fixed order. When the dimension is $i\ge k_1$, the parallel face that comes next has $i2^{i-1}$ edges. If one of them is active, it and the edge to the fired face make its end fire, and Lemma \ref{faces}(i) applies. The additional edges are independent of the search. So the probability that this fails for some $i$ is at most
\[ n\exp\bigl(-q'k_12^{k_1-1}\bigr)\le n\exp\bigl(-\tfrac12(C-C')n^2k_1\bigr)\to0 . \]
All in all an edge is active at the start with probability at most $Ch_n$. By monotonicity $P_n(Ch_n)\to1$.

\subsection*{Proof of (c)}
Choose $\alpha_1$ with $\alpha<\alpha_1<\sqrt2\log(C/\Cs)$ and $\varepsilon>0$ with $\tilde C=(1-\varepsilon)2^{-\alpha_1/\sqrt2}C>\Cs$. Let $s=\lceil\alpha\sqrt n\rceil+1$ and $n'=n-s$. Then $\sqrt{2n}-\sqrt{2n'}\to\alpha/\sqrt2$ and $n'/n\to1$, so $(1-\varepsilon)Ch_n\ge\tilde Ch_{n'}$ for large $n$. Fixing the last $s$ coordinates splits $Q_n$ into $2^s$ disjoint copies of $Q_{n'}$. Let each edge be active at the start with probability $(1-\varepsilon)Ch_n$, and run the process in each copy with the edges inside this copy only. Then each copy fires completely with probability at least $\frac34$ for large $n$, by (a), and the copies are independent. So none does with probability at most $4^{-2^s}=2^{-2^{s+1}}$. As in the proof of (a), additional edges with probability $\varepsilon Ch_n$ let a fired copy grow to $Q_n$, except with probability at most $s\exp(-\varepsilon Ch_nn'2^{n'-1})$. The exponent is $-2^{n-O(\sqrt n)}$. Both probabilities are at most $\frac12\,2^{-2^{\alpha\sqrt n}}$ for large $n$. \qed

\section*{Sources}
The question and the bounds of order $\sqrt n$ are from \cite{ZZZ}, and so is the idea of following growing subcubes with a count of their edges for this process. The union bound over subcubes that are built step by step, the first subcube of a critical size and the constant as a zero of a power series are known from the vertex process \cite{BBM}. The series $F$ and its zero are known from the count of acyclic digraphs \cite{RRW}. In a search on 26 December 2026 I found no earlier answer for $K_{1,3}$.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT found part (a) for $C\ne\Cs$ and its proof. Anthropic's Claude checked the proof line by line, did the numerical calculation and the simulations, and wrote the program and this text. Google's Gemini reviewed the first proof and later this text, each in two parts. Every part had one deliberate error, and it found all four. It also found the inequality $b_m\le3\beta^m$, which gives the case $C=\Cs$ and part (b), and part (c). The proof has not been formalized. The program \texttt{checks.py} in the supplementary files repeats the checks of finite statements and computes Table \ref{tab}.

\end{document}